\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,enumitem,booktabs,microtype}
\usepackage[hmargin=1in,vmargin=.95in]{geometry}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{153F60}
\definecolor{accent}{HTML}{00675C}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={The PPAD and CLS Hierarchies Collapse -- An Oracle Separation for PPADS},pdfauthor={Mohammad Hajiaghayi}}

\makeatletter
\g@addto@macro\normalsize{%
 \@setfontsize\normalsize\@xipt{13.2pt}% 11pt article: 10.95pt type, 13.2pt baseline
 \abovedisplayskip=8pt plus 2pt minus 2pt
 \belowdisplayskip=8pt plus 2pt minus 2pt
 \abovedisplayshortskip=3pt plus 1pt minus 1pt
 \belowdisplayshortskip=5pt plus 2pt minus 1pt
}
\normalsize
\renewcommand\section{\@startsection{section}{1}{\z@}%
 {-2.2ex plus -.7ex minus -.3ex}{.9ex plus .2ex}{\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
 {-1.8ex plus -.6ex minus -.2ex}{.7ex plus .2ex}{\normalfont\normalsize\bfseries}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}%
 {-1.5ex plus -.5ex minus -.2ex}{.5ex plus .2ex}{\normalfont\normalsize\bfseries}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}%
 {1.4ex plus .5ex minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\renewcommand\@maketitle{%
 \newpage
 \begingroup
 \centering
 {\LARGE\@title\par}
 \vskip .75em
 {\normalsize\lineskip .4em
  \begin{tabular}[t]{c}\@author\end{tabular}\par}
 \ifx\@date\@empty\else\vskip .5em {\normalsize\@date\par}\fi
 \endgroup
 \par\vskip .8em
}
\makeatother
\renewenvironment{abstract}{%
 \par\addvspace{.5\baselineskip}\normalfont\normalsize
 \begin{list}{}{%
  \setlength{\leftmargin}{.05\textwidth}%
  \setlength{\rightmargin}{\leftmargin}%
  \setlength{\labelwidth}{0pt}\setlength{\labelsep}{0pt}%
  \setlength{\itemindent}{0pt}\setlength{\listparindent}{0pt}%
  \setlength{\topsep}{0pt}\setlength{\partopsep}{0pt}%
  \setlength{\parsep}{0pt}%
 }%
 \item\relax
 {\centering\bfseries\abstractname\par}%
 \nobreak\vspace{.35\baselineskip}\noindent\ignorespaces
}{\par\end{list}\addvspace{.8\baselineskip}}
\newtheoremstyle{compactplain}
 {6pt plus 2pt minus 2pt}{6pt plus 2pt minus 2pt}
 {\itshape}{}{\bfseries}{.}{.5em}{}
\newtheoremstyle{compactremark}
 {6pt plus 2pt minus 2pt}{6pt plus 2pt minus 2pt}
 {\normalfont}{}{\itshape}{.}{.5em}{}
\theoremstyle{compactplain}

\usepackage[breakable,skins]{tcolorbox}
\newcounter{algorithm}
\makeatletter
\newtcolorbox[use counter*=algorithm]{algorithm}[1]{
    before upper={\setlength{\parindent}{0pt}\protected@edef\@currentlabel{\p@algorithm\thealgorithm}},
    nameref={#1},
    enhanced,breakable,lines before break=8,
    title={Algorithm \thealgorithm. #1},
    title after break={Algorithm \thealgorithm. #1 (continued)},
    fonttitle=\normalfont\bfseries,fontupper=\normalfont,
    colback=white,colbacktitle=white,coltitle=black,colframe=black,
    boxrule=0pt,leftrule=0pt,rightrule=0pt,toprule=.5pt,bottomrule=.5pt,
    frame hidden,
    overlay={\draw[black,line width=.5pt]
      ([yshift=-.25pt]frame.north west)--([yshift=-.25pt]frame.north east);},
    borderline south={.5pt}{0pt}{black},
    arc=0pt,outer arc=0pt,boxsep=0pt,
    left=0pt,right=0pt,top=4pt,bottom=4pt,
    lefttitle=0pt,righttitle=0pt,toptitle=4pt,bottomtitle=3pt,titlerule=0pt,
    before skip=7pt plus 2pt minus 1pt,after skip=7pt plus 2pt minus 1pt}
\makeatother
\setlist[enumerate]{itemsep=1.5pt plus .5pt minus .5pt,topsep=4pt plus 1pt minus 1pt,parsep=.5pt,partopsep=1pt}
\setlist[itemize]{itemsep=1.5pt plus .5pt minus .5pt,topsep=4pt plus 1pt minus 1pt,parsep=.5pt,partopsep=1pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\PPAD}{\mathrm{PPAD}}
\newcommand{\PPADS}{\mathrm{PPADS}}
\newcommand{\PLS}{\mathrm{PLS}}
\newcommand{\CLS}{\mathrm{CLS}}
\newcommand{\EOL}{\mathsf{EndOfLine}}
\newcommand{\SOL}{\mathsf{SinkOfLine}}
\newcommand{\DAG}{\mathsf{SinkOfDAG}}
\newcommand{\Either}{\mathsf{Either}}
\newcommand{\fall}[2]{(#1)_{\underline{#2}}}
\newcommand{\blank}{\bot}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}

\title{\textbf{The PPAD and CLS Hierarchies Collapse}\\[3pt]
       {\large\bfseries\color{ink}An Oracle Separation for PPADS}}
\author{Mohammad Hajiaghayi\\University of Maryland, College Park\\
\href{mailto:hajiagha@umd.edu}{\texttt{hajiagha@umd.edu}}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Does End-of-Line become harder when its defining circuits contain End-of-Line gates? We give a polynomial-time many-one reduction to a single ordinary instance, including all the mutually consistent answers needed to verify the returned endpoint. This collapses the PPAD hierarchy of Ghentiyala and Li. We also prove collapse for three presentations of continuous local search (CLS), using its characterization as an intersection. The reduction assigns a sign to each distinct query and pairs two computations that discover the same queries in different orders.

For PPADS, where only a sink is acceptable, we prove an oracle separation between the first two levels. The separation holds with just one search gate in the predecessor circuit, even when each inner instance has exactly two sinks and either one yields the same predecessor. With a unique inner sink, a uniform reduction works. Thus the distinction between one and two answers is sharp for black-box reductions.
\end{abstract}

\section{Introduction}

Two small circuits describe an exponentially large directed graph. One proposes a successor, the other a predecessor, and an edge requires agreement. Given a source, End-of-Line asks for another endpoint. What if computing a single successor already requires finding an endpoint in a second graph? Each vertex can ask different questions, and later questions can depend on earlier answers. We show that \emph{one ordinary endpoint search still suffices}, even when verification requires identical replies to every repetition of a question.

Write \(\PPAD\) for the class defined by reduction to End-of-Line and \(\PPADS\) for its sink-only variant. Write \(\PLS\) for polynomial local search and \(\CLS\) for continuous local search. In the model of Ghentiyala and Li~\cite{GL}, for classes \(\mathcal A,\mathcal B\) with specified complete problems, write \(\mathcal A^{\mathcal B}\) for the class of problems reducible to the complete problem of \(\mathcal A\) with gates for the complete problem of \(\mathcal B\) inside its circuits. Write \(\mathcal A^*\) for the union over fixed positive depths. A class is \emph{self-low} if its second level is already its first.

Ghentiyala and Li~\cite[Section 1.4, Question 1]{GL} ask whether PPAD, PPADS and CLS are self-low. Ghentiyala, Korten and Pitassi~\cite[Section 4, before Corollary 4.7]{GKP} again identify the status of End-of-Line as unknown. We answer the PPAD question and the CLS question for the complete problems specified below.

\begin{theorem}[Directed search and continuous local search]\label{thm:main}
Use internally consistent gates and End-of-Line for PPAD. For CLS use any of three presentations, namely the choice between an End-of-Line and a Sink-of-DAG instance, the End-of-Potential-Line problem, or the Boolean evaluation problem in Section~\ref{sec:finite}. Then
\[
 \PPAD^{\PPAD}=\PPAD,\qquad \PPAD^*=\PPAD,\qquad
 \CLS^{\CLS}=\CLS,\qquad \CLS^*=\CLS .
\]
The first equality follows by pairing the two evaluations of every successful edge test. The second iterates this reduction on the inner problem. The third applies the directed reduction and self-lowness of PLS to the two sides of the intersection characterizing CLS. The fourth iterates that argument. Each reverse inclusion uses circuits without oracle gates.
\end{theorem}

\noindent
The directed reduction works relative to every common external oracle. Here a common oracle supplies ordinary data bits to every algorithm and circuit, including the circuits inside gate inputs. Allowing only a sink changes what can be achieved in this model.

\begin{theorem}[One inner sink versus two]\label{thm:negative}
If every queried Sink-of-Line instance has a unique sink, nested Sink-of-Line reduces in polynomial time to ordinary Sink-of-Line. There is a Boolean oracle relative to which
\[
       \PPADS\ \subsetneq\ \PPADS^{\PPAD}
       \ \subseteq\ \PPADS^{\PPADS}.
\]
The first containment follows by omitting gates and is strict by the lower bound for a single End-of-Line gate in the predecessor circuit. The second inclusion follows because a sink solves End-of-Line. We count a gate once in the circuit description, however often the verifier evaluates it. The same lower bound for Sink-of-Line gates holds even with exactly two sinks per query and a common predecessor value for both.
\end{theorem}

\noindent
The theorem rules out a relativizing proof of self-lowness for PPADS. The ordinary, unrelativized equality remains unresolved by our results.

\paragraph{Why direction matters.}
An inner answer can witness a missing outgoing edge or a missing incoming edge. The latter reverses the direction in which a computation must be connected to its neighbors. The outer sign multiplied by one sign per distinct query input records this direction. At a successful outer edge the two computations visit exactly the same queries, so their inner signs agree. For sink finding, a reverse failure is unusable. Uniqueness eliminates all such failures in the inner matching. With two sinks, even one reverse failure suffices to hide the information a reduction would need.

\section{Search problems and prior work}\label{sec:model}

\paragraph{Reductions and gates.}
A problem in the class TFNP of total NP search problems is a polynomially balanced, polynomial-time verifiable relation with a solution on each input~\cite{MP}. A polynomial-time many-one reduction maps instances and decodes \emph{every} solution of the new instance into a solution of the original. Both maps are deterministic and polynomial time. We require circuit problems to have a verifier that accesses the input functions only by evaluation, with totality for all functions of the stipulated type. For a circuit problem \(A\) and a total search problem \(B\), let \(A^B\) denote the following relation~\cite[Definitions 3.3--3.8]{GL}. The circuits for \(A\) may contain gates returning solutions to \(B\). The verifier receives an outer solution together with all gate answers used in checking it. It evaluates every gate of each requested circuit in a fixed topological order, checks every oracle answer, and requires identical answers for identical query strings, even across different circuit evaluations. A joint circuit returning several outputs is evaluated in full.

We use output widths fixed by query length, large enough to hold every valid reply. In a convention accepting a solution as a suffix, our construction pads that suffix on the left with zeros and uses the full padded string consistently. Unused witness slots can be filled with zeros. Malformed descriptions have a fixed, efficiently computable answer. We use explicit wire lists and allow unused input wires. Every finite consistent table of valid answers extends to a function choosing one solution on every input, since \(B\) is total. This proves totality of the nested relation by applying totality of \(A\) to any such function. The verifier only needs the finite part it reads.

At depth one use the complete problem itself. At each subsequent depth use the original outer problem with gates for the entire preceding problem. A reply at such a gate includes its entire certificate. The consistency test compares these full replies within one verification. The preceding verifier checks each child certificate separately. Distinct child verifications need not share a table of their internal queries. The class at a level consists of all problems reducing to that level. Iteration always means a fixed number of levels for each reduction.

\paragraph{Directed problems.}
For a positive integer \(m\), use \(m\)-bit names, with \(0\) the all-zero name. Let \(S\) and \(P\) be the successor and predecessor maps on these names. We require \(P(0)=0,\ S(0)\ne0\). The first condition reserves the predecessor of zero. The second rules out a stationary start. They can be enforced syntactically by fixing the predecessor of zero and replacing a zero successor of zero by the name one. These conventions apply to every evaluation, including those made with search gates. Write \(\EOL\) for End-of-Line. For a name \(x\), the acceptance test is
\begin{equation}\label{eq:eol}
 P(S(x))\ne x \quad\text{or}\quad
 \bigl(x\ne 0\ \text{and}\ S(P(x))\ne x\bigr).
\end{equation}
The first test defines a forward failure, the second excludes the distinguished name from the reverse test, and the last defines a reverse failure~\cite[Definition 2.8]{GL}. Write \(\SOL\) for Sink-of-Line, which accepts just the forward failure~\cite[Definition 2.9]{GL}. We use \emph{sink} in this precise sense, including when both tests fail at a name.

For each name \(x\) make a positive copy \(+x\), and for each nonzero name \(y\) make a negative copy \(-y\). These symbols denote tagged names, with signs \(+1\) and \(-1\). Match the two copies exactly when
\begin{equation}\label{eq:match}
                 S(x)=y,\qquad P(y)=x .
\end{equation}
The first equality requires the forward proposal and the second its confirmation. This is a partial matching since each map is single-valued. An unmatched negative copy certifies a reverse failure. An unmatched positive copy certifies a forward failure, including when its successor is zero. Indeed the source convention then makes the original name nonzero, while the predecessor of zero is zero. There is one more positive copy than negative copies, and every matched edge uses one of each. Thus there is always an unmatched positive copy. A name can have two unmatched copies, which must be kept separate in our construction.

\paragraph{Equivalent matching inputs.}
Conversely, consider a partial matching given by reciprocal pointers on a left set one larger than the right set. Index the left side by all names and the right side by the nonzero names, padding as follows. Add a matched dummy pair and enough matched pairs to reach a power of two on the left. Use the true pointers on matched elements. Send every unmatched element to the opposite dummy, which points back only to its own mate. Set the predecessor of zero to zero. These maps preserve exactly the unmatched copies and take only a constant number of pointer probes. For arbitrary proposals, both sides can first check reciprocity locally. This encoding will allow us to count solutions without artifacts from padding.

\subsection{What was previously known}

\paragraph{Two kinds of access.}
Papadimitriou~\cite{Pap} developed the parity classes, and Johnson, Papadimitriou and Yannakakis~\cite{JPY} introduced PLS. Buss and Johnson~\cite[Theorem 6.1 and Corollary 6.2]{BJ} proved Turing closure for PPA, PPAD, PPADS and PLS. In a Turing reduction one polynomial-time computation uses polynomially many answers. Here the calls occur in the local rules of an entire succinct graph. An algorithm that could request each of its neighbors from a search oracle would still have to locate an endpoint. This is the distinction between ordinary Turing closure and the question studied here.

\paragraph{Iteration and intersections.}
Theorems 5.2, 5.8 and 5.10 of Ghentiyala and Li~\cite{GL} collapse the hierarchies for undirected parity (PPA), polynomial local search and lossy codes (LOSSY), respectively. For PPA a pairing can be traversed in either direction. A directed construction must also decide which end supplies the successor. Ghentiyala, Korten and Pitassi~\cite[Sections 3--5]{GKP} distinguish the two consistency conventions, study iteration of the weak pigeonhole principle, and separate its second level from the ordinary pigeonhole problem in the black-box model. Their Corollary 4.7 gives a conditional collapse for a choice between directed and local search. Their iteration permits inconsistent replies. Our upper bounds hold with this relaxation for the Boolean presentations in Theorem~\ref{thm:main}, keeping our source conventions. Their Definition~2.10 uses arithmetic circuits on a three-dimensional cube. Extending the oracle interface to such circuits would require a separate argument. They also eliminate unique-solution Sink-of-Line gates from a pigeonhole circuit, allowing a witnessed failure of uniqueness~\cite[Theorem 5.8]{GKP}. Our outer problem in the uniqueness result is itself Sink-of-Line.

Daskalakis and Papadimitriou~\cite{DP} placed CLS in both PPAD and PLS. Fearnley, Goldberg, Hollender and Savani~\cite[Theorem 6.1]{FGHS} proved the converse inclusion for the intersection. G\"o\"os and coauthors~\cite[Theorem 1]{Further} gave a combinatorial characterization by End-of-Potential-Line. We use the intersection theorem only after obtaining the two upper bounds for the \emph{same nested relation}. An ordinary reduction that inspects circuit syntax need not lift to circuits with search gates.

\paragraph{Lower bounds.}
Hub{\'a}{\v c}ek, Khaniki and Thapen~\cite[Theorem 32]{HKT} separate PPAD from the intersection of PPA and PPADS in the decision-tree model. Such a separation compares classes at the first level. We compare ordinary PPADS to the result of adding gates even for the smaller class PPAD. The connection between black-box PPADS and unary Sherali--Adams proofs was established by G\"o\"os and coauthors~\cite[Section 6.2]{Sep}. Jain, Li, Robere and Xun~\cite[Definition 4.4 and the subsequent discussion]{JLRX} use a matching pseudodistribution, a consistent family of probabilities on small sets of observations. Our probabilities on forward pointers alone are precisely the uniform injection probabilities in that construction, going back to Georgiou and Magen~\cite[Lemma 2]{GM}. The difficulty is to answer probes of the inverse direction as well. We give those inverse choices signed weights and use two different sizes of partial matching to make every observable probability nonnegative. A direct counting argument will suffice, so no proof-complexity characterization is needed as a black box.

\begin{table}[ht]
\centering
\caption{What is known about iteration. The last three rows concern the results proved here. A common oracle supplies ordinary input bits at both levels.}
\label{tab:comparison}
\begin{tabular}{@{}p{.22\linewidth}p{.43\linewidth}p{.275\linewidth}@{}}
\toprule
Outer problem & Inner access and conclusion & Reference\\
\midrule
PPA, PLS, LOSSY & Each class absorbs its own gates. & Ghentiyala and Li~\cite{GL}\\[3pt]
Weak pigeonhole & Two levels escape ordinary pigeonhole under black-box reductions. & Ghentiyala et al.~\cite[Corollary 5.5]{GKP}\\[3pt]
Pigeonhole & Unique sink gates can be eliminated, with a nonuniqueness alternative. & Ghentiyala et al.~\cite[Theorem 5.8]{GKP}\\
\midrule
PPAD & Any inner problem in PPAD can be eliminated, also with a common oracle. & Theorem~\ref{thm:directed}\\[3pt]
CLS & Any inner problem in CLS can be eliminated in the three presentations. & Section~\ref{sec:cls}\\[3pt]
PPADS & Unique inner sinks suffice for collapse. Two suffice for an oracle separation. & Proposition~\ref{prop:unique} and Corollary~\ref{cor:depth}\\
\bottomrule
\end{tabular}
\end{table}

\section{Our Approach and Techniques}\label{sec:idea}

\subsection{Two orders for the same computation}

One way to look for an endpoint is to try a positive or negative copy and test whether it is unmatched. From a positive copy, compute its successor and then that successor's predecessor. From a negative copy, compute its predecessor and then that predecessor's successor. If the copies match, the two tests evaluate the same two inputs, in opposite orders. This symmetry is the starting point of the reduction.

We have to implement each of these tests without solving the search problems inside it. For now suppose that each query asks for an endpoint. At a new query try any signed copy of the inner instance. A matched trial is paired off immediately with its mate. An unmatched trial gives an answer with which to continue. In this way each incomplete computation gives rise to many possible extensions. A vertex in our new graph records just one list of trials. Computing a neighbor of the list never requires generating all its extensions.

\paragraph{The problem with positions.}
Consider a matched pair \(+x,-y\). Call the full input string of an oracle query its \emph{key}. Let \(a,b,c\) denote three distinct inner inputs. Suppose the evaluation at \(x\) asks for \(a,b\), while the evaluation at \(y\) asks for \(b,c\). These lists could themselves depend on earlier answers. Figure~\ref{fig:orders} shows why swapping two substrings of the trial list fails. In one order, \(b\) is first requested in the evaluation at \(x\). In the other, it is first requested at \(y\). A second independent trial for \(b\) could even choose a different endpoint.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
  key/.style={draw=ink,rounded corners=2pt,minimum width=1cm,minimum height=.54cm,fill=ink!4},
  hit/.style={draw=accent,dashed,rounded corners=2pt,minimum width=1cm,minimum height=.54cm,text=accent}]
\node[anchor=east] at (0,1.25) {Start at \(+x\)};
\node[anchor=east] at (0,0) {Start at \(-y\)};
\node[anchor=east] at (1.13,1.25) {at \(x\)};
\node[key] at (1.83,1.25) {\(a\)};
\node[key] at (3.08,1.25) {\(b\)};
\draw[->,ink] (3.87,1.25)--(4.53,1.25);
\node[anchor=east] at (5.57,1.25) {at \(y\)};
\node[anchor=east] at (1.13,0) {at \(y\)};
\node[key] at (1.83,0) {\(b\)};
\node[key] at (3.08,0) {\(c\)};
\draw[->,ink] (3.87,0)--(4.53,0);
\node[anchor=east] at (5.57,0) {at \(x\)};
\node[hit] at (6.25,1.25) {\(b\)};
\node[key] at (7.50,1.25) {\(c\)};
\node[key] at (6.25,0) {\(a\)};
\node[hit] at (7.50,0) {\(b\)};
\draw[->,ink] (8.3,1.25)--(9.0,1.25);
\draw[->,ink] (8.3,0)--(9.0,0);
\node at (10.16,1.25) {\((a,b,c)\)};
\node at (10.16,0) {\((b,c,a)\)};
\end{tikzpicture}
\caption{Solid boxes request a new trial. Dashed boxes read an existing answer. The lists at right give the order of first requests. Both lists use the same signed trial for each key.}
\label{fig:orders}
\end{figure}

The remedy is to keep both an order and a table. The list in order of first requests names the vertex. The table, recovered from the list, determines how to replay the computation from the other end. This replay starts with an empty working table. It consults the original table only to supply the trial for a fresh key. Thus it reconstructs the correct order even when a query depends on several preceding answers.

\paragraph{Why the sign is attached to a key.}
The sign of a list is the product of the signs of its trials, including the outer one. At a successful outer match the two lists have the same inner factors, once for each distinct input. Their outer factors are opposite. At a successful inner match, changing just the last trial to its mate also reverses the product. Hence both kinds of match admit the same direction rule. Keeping only the answer string could destroy this property when two opposite trials decode to the same string.

\paragraph{From partial computations to lines.}
A list needs one more incidence besides its possible match. If the last name is nonzero, we can always switch its sign. If the last name is zero, it has only a positive copy. Link that list to the prefix that requested the trial. Seen from the prefix, this edge is precisely the continuation at a fresh query. These two rules leave only the empty list and verified solutions unbalanced. In particular, the construction never tests whether a computation lies on the path from the empty list.

\subsection{Why sink finding behaves differently}

When each inner instance has one sink, the excess of one positive copy leaves no unmatched negative copy. All inner answers preserve the sign. With two sinks, there is exactly one unmatched negative copy. Leaving it unconnected can create a sink when the computation was entered with negative sign. We show that the obstacle persists for every deterministic black-box reduction within the probe bound of Section~\ref{sec:count} by exploiting precisely this one extra unmatched copy.

Imagine one more row than column. Each row points to a column. The inverse pointer of each column is hidden in an inner matching, as a label on its unmatched elements. An observer who sees a few row pointers should see an injection. But a column would then have more than one unit of total probability spread among its candidate owners. We cancel the excess by assigning negative weight to the possibility that the column has no owner. This is only an auxiliary calculation.

The important step is making the probabilities of \emph{observations} nonnegative. For an ownerless column we subtract twice the distribution with two sinks from three times the distribution with one sink. This has total mass one, but seeing even one unmatched element gives negative mass on a short transcript. The two negative signs cancel. Records seeing only matched edges contribute a small correction, which we bound even for records of exponentially small probability. A counting argument then rules out a reduction to ordinary sink finding.

\section{Eliminating the inner searches}\label{sec:directed}

\begin{theorem}\label{thm:directed}
For every fixed total search problem \(B\) in PPAD, the problem \(\EOL^B\) has a polynomial-time many-one reduction to \(\EOL\). The reduction is uniform and works relative to any common external oracle for which the given reduction of \(B\) works.
\end{theorem}

\subsection{Histories and their verification}

Fix a reduction of \(B\) to End-of-Line, with instance map \(f\) and solution decoder \(g\). A \emph{trial} is a signed copy in the relevant matching. The outer trial is for the given instance. For a query string \(q\), its first use requires a trial for \(f(q)\). If this trial is unmatched, its unsigned name solves the reduced instance by Section~\ref{sec:model}. It supplies the answer obtained by applying \(g\) to \(q\) and the unsigned name. The table is indexed by \(q\), even if different questions reduce to identical instances.

A \emph{history} is a nonempty list of trials. For a proposed history \(H\), run Algorithm~\ref{alg:replay}. The matching test at either level uses the two full evaluations described in Section~\ref{sec:idea}, including the evaluation at zero when a positive trial has zero successor. For joint circuits we evaluate both outputs at each requested name, even when we need only one. Read every trial only when requested. Reject any out-of-range trial, noncanonical encoding, or list with unread trials at a stop. A history is valid if it passes these checks. In particular, the request event occurs only when the history has no remaining trial. Write \(\chi(H)\) for the product of the signs in the list, including any last matched trial.

\begin{algorithm}{Replay a proposed history}\label{alg:replay}
\textbf{Input.} The outer instance and a nonempty list \(H\). Start with an empty table.
\begin{enumerate}
\item Read the outer trial. Run its matching test. Apply the following rule at every search gate, both here and in step 3.
\item \emph{Gate rule.} For a query \(q\), return the stored reply if present. Otherwise do the following.
\begin{enumerate}[label=(\alph*)]
\item If no trial remains, stop with \emph{request}, recording the pending query.
\item Read a trial of \(f(q)\). If it matches, stop the entire simulation with \emph{inner match}, recording its mate.
\item Store this signed trial and its decoded reply under \(q\). Return the reply and resume the suspended evaluation.
\end{enumerate}
\item If the outer test succeeds, stop with \emph{outer match}, recording the mate. Otherwise run the prescribed verifier from the beginning on the outer name, keeping the table. On completion stop with \emph{answer}, recording the name and the gate replies from this verifier run.
\end{enumerate}
\end{algorithm}

At an outer failure, every extension of the table preserves the two evaluations already made. Consequently the verifier accepts whenever it finishes. In particular, it may check both disjuncts of~\eqref{eq:eol} even if the first already certifies a solution. Any further queries use the same rule. Only answers from the actual verification, with repetitions in the required order, go into the output. Extra trial information remains internal.

\subsection{Pairing the successful tests}

\begin{lemma}[Reversal of the two evaluations]\label{lem:reverse}
Valid histories ending at a match admit a polynomial-time involution that reverses \(\chi\). It preserves the matched pair, including all signed answers to distinct inner queries completed before the match.
\end{lemma}
\begin{proof}
At an inner match replace only the last trial by its mate. The unchanged prefix requests precisely the same instance, and both trials stop there. They have opposite signs and are each other's mates.

At an outer match let \(T\) be the resulting table of signed inner trials. Every entry is unmatched in its own instance. Replace the outer trial by its mate, then replay the test with an empty working table. Each time a new key appears, append its trial from \(T\) and insert it into the working table. Repeated keys supply their stored replies.

To justify the lookup, fix any total choice function extending the decoded entries of \(T\). The original test under that function has precisely its recorded trace, by induction in gate order. In particular, the two complete evaluations at the matched names \(x,y\) use exactly the keys in \(T\) between them. Under the same function the test from the other copy runs those very evaluations in reverse order by~\eqref{eq:match}. Each query input is determined by preceding gates in its own evaluation, independent of which questions have been seen before. Thus the replay encounters no new key and omits no old key. It obtains the same match. The total function is used only in this argument.

The two lists contain one identical signed trial per key of \(T\), possibly in different orders. Only the outer sign changes. Finally the starting copy and \(T\) uniquely determine the order of first uses. Reversing once more therefore reconstructs the entire original list.
\end{proof}

\subsection{The directed graph}

Use a new source \(s\) and one vertex per valid history. Every history has a first incidence, which enters a positive history and leaves a negative history. A second incidence, when present, has the opposite direction. Algorithm~\ref{alg:edges} specifies the neighbors. A sign switch changes the tag of the last copy while retaining its unsigned name.

\begin{algorithm}{Compute the two incidences of a valid history}\label{alg:edges}
\textbf{Input.} A valid history \(H\) and its replay result. Use \(s\) for the empty prefix.
\begin{enumerate}
\item \textbf{First incidence.} If the last name is nonzero, switch its sign. Otherwise delete the last trial, necessarily \(+0\). Direct this incidence into \(H\) for positive product and out of \(H\) for negative product.
\item \textbf{Second incidence.} At a request append \(+0\) of the pending instance. At either kind of match use the partner from Lemma~\ref{lem:reverse}. At an answer leave this incidence absent. When present, direct it out of \(H\) for positive product and into \(H\) for negative product.
\end{enumerate}
\end{algorithm}

\begin{lemma}\label{lem:edges}
These local rules agree at both ends of every edge. Only \(s\) and answer histories have total degree one. The answer histories are sinks exactly when their product is positive.
\end{lemma}
\begin{proof}
The need for the last trial is determined by the strict prefix. For a singleton list the outer trial is always required. Otherwise the prefix stops at the request for that last trial. Hence switching the sign at a nonzero name always gives another valid history. After the switch no unread trial remains, so a new request, match or answer is a valid stop. This operation is its own inverse and changes the product sign, so the two first incidences agree.

Deleting \(+0\) exposes exactly the preceding request, except at the singleton list, whose prefix is \(s\). Appending \(+0\) preserves the sign. Thus the second incidence of the prefix and the first incidence of its extension give the same directed edge. In the exceptional case the edge runs from \(s\) to the singleton \(+0\).

Finally, paired matches give opposite signs by Lemma~\ref{lem:reverse}, so their second incidences agree. This exhausts the possibilities. Two incidences to the same neighbor form a directed two-cycle and create no endpoint. At an answer only the first incidence remains, with the claimed direction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:directed}]
Name \(s\) by zero. Use a nonzero tag, a length, signed fields of sufficient width and zero padding for each history. Use self-pointers for missing neighbors and both self-pointers on invalid encodings. These conventions produce no artificial failures. In fact each balanced vertex has either two reciprocal incidences or two self-pointers. The source has a genuine successor whose predecessor is the source. A one-incidence history has one genuine neighbor and a self-pointer on its missing side, so precisely that side fails its inverse test. By Lemma~\ref{lem:edges} every returned name is an answer history. Replay decodes it.

The number of trials is at most one plus the number of oracle gate visits in two outer evaluations and a full verification. All these visits together are polynomially bounded in the input length. The reductions \(f,g\), each inner matching test and the storage for each table entry have polynomial cost on polynomial-length inputs. Choose the list capacity from the bound on gate visits. A pending request already counts as a visit, so its extension fits. A constant number of replays computes either neighbor, including a reverse replay if necessary. Unrolling these deterministic bounded computations and hardwiring the original instance produces the two circuits in polynomial time. No operation follows a path in an inner graph. If necessary pad the names with zeros so that the circuit size is polynomial in the name width. Treat other padding as invalid. With a common Boolean oracle, unroll each query with one gate per possible query length and select the bit for the actual length. The time bound gives only polynomially many lengths. All arguments hold with its answers fixed.
\end{proof}

\paragraph{Other source conventions.}
If a failed source condition is an allowed answer, first use the normalized maps for the construction. On an outer failure, test the original conditions with the same table before completing verification. Return a failed condition if one occurs. Otherwise normalization did not change the maps at zero, and the witnessed failure remains valid. This also handles a convention requiring the first edge to be reciprocal. A malformed ordinary inner instance can instead be replaced by the two-name instance with a single edge from zero to one with a decoder returning its prescribed defect.

\paragraph{Iteration.}
Taking \(B\) to be End-of-Line proves the second-level upper bound. If the preceding complete problem is in PPAD, use its entire relation as \(B\) in Theorem~\ref{thm:directed}. This proves the next upper bound without replacing a nested certificate by just its outer name. Induction and the gate-free inclusion prove the PPAD assertions of Theorem~\ref{thm:main}. Under the relaxed consistency rule of~\cite{GKP}, take the preceding \emph{relaxed} relation as the inner problem. It is in PPAD by induction. Our consistent outer transcript is also an allowed relaxed transcript. In particular the hypothesis of~\cite[Theorem 7.1]{GKP}, that PPADS reduces to some fixed End-of-Line level, would imply containment in PPAD itself.

\section{Continuous local search}\label{sec:cls}

We give the argument first for the intersection problem. We then verify that it works for End-of-Potential-Line and a finite evaluation version of continuous local optimization. Specifying the interface matters because in a nested instance the evaluations themselves can ask questions.

\subsection{The two reductions}

Write \(\DAG\) for Sink-of-DAG in the following standard PLS formulation~\cite[Definition 2.11]{GL}. There is a proposed next state and an integer score at each state. The start is zero. Redirect a stationary start to one, so it always points to a different state. Find a nontrivial move whose destination is fixed or whose destination score is at most its origin score. Scores have polynomial bit length and can be shifted by a common constant to be nonnegative. Pad state names if needed to accommodate the score field, fixing unused names at themselves. In particular, if all nontrivial moves strictly improve the score, each solution points to a fixed point.

Let \(\Either\) take an End-of-Line instance and a Sink-of-DAG instance and accept a tagged solution to either. We use
\[
                     \CLS=\PPAD\cap\PLS .
\]
The inclusion into both classes is due to Daskalakis and Papadimitriou~\cite{DP}, and the reverse inclusion is the intersection theorem of Fearnley and coauthors~\cite{FGHS}. Thus \(\Either\) is complete for CLS. Membership follows by solving the first component for PPAD and the second for PLS. For hardness, apply both reductions of a problem in the intersection and use the decoder indicated by the returned tag.

\begin{lemma}\label{lem:either}
If \(B\) is in CLS, then \(\Either^B\) is in CLS.
\end{lemma}
\begin{proof}
For the PPAD upper bound, keep the directed component and apply Theorem~\ref{thm:directed}. The returned verification supplies the required gate answers for that tag. For PLS, keep the local search component. Replace each \(B\) gate by its instance map to Sink-of-DAG, a Sink-of-DAG gate, and its decoder. At each query width use a single polynomial upper bound on the size of the translated instance. Compute the translated length and the string padded on the right to that bound. For each possible length put one gate on the prefix of that length. Only the gate for the computed length is active. All gates are evaluated, including the inactive ones, whose queries are total even for malformed descriptions. Select the active reply and deterministically extract a valid suffix by testing candidate suffixes in length order before decoding. Pad the decoded answer to the original width. Replaying the translated evaluations recovers the original gate replies. Equal inputs are transformed identically and the decoder is deterministic. Equal original inputs therefore receive identical replies, including their padding. An inactive gate sharing a query with an active one simply uses the same valid reply. There are polynomially many lengths, so the substitution costs polynomial size. Self-lowness of PLS~\cite[Theorem 5.8]{GL} eliminates the new gates. Both reductions solve the same relation, proving membership in the intersection.
\end{proof}

For clarity the verifier for \(\Either\) evaluates only the selected component. If the two components are bundled into one circuit, the selected projection runs that entire circuit, with the unused outputs ignored. The same proof then records the additional gate replies.

\begin{lemma}[Transfer through local evaluations]\label{lem:lift}
Let \(A\) be a CLS-complete circuit problem with black-box polynomial-time many-one reductions to both End-of-Line and Sink-of-DAG. Here the reduction produces target circuits with gates for evaluations of the input functions. These circuits, the transformation and the decoder use the functions only by evaluation, and the reduction is correct for every choice of functions of the specified type. For every \(B\) in CLS, the problem \(A^B\) is in CLS.
\end{lemma}
\begin{proof}
Fix either target problem. The lifting argument of Ghentiyala and Li~\cite[Theorem 4.3 and Corollary 4.4]{GL} applies. Its hypotheses are the specified outer reduction, a reduction of \(B\) to the target, a reduction of the target with \(B\) gates to the target, and Turing closure of the target. The second follows from the intersection theorem, the third from the directed or local search argument above, and the fourth from Buss and Johnson~\cite{BJ}.

Here is how consistency is preserved. During the instance transformation, answer fresh questions by ordinary oracle calls and keep a table. Hardwire this table into the generated circuits, giving a cached answer priority over any raw reply produced on the same input. At each evaluation of an input function, insert the entire original circuit with this priority rule. Solve the resulting target with search gates by its many-one reduction to the ordinary target. Merge into the table only answers for keys absent from the original table, ignoring any unused replies overridden by the circuit. Continue the decoder and then the original verifier with the same table, using ordinary oracle calls for new questions. Every resulting table extends to a choice function. Under any such extension, induction in gate order reproduces the evaluated values of the simulated functions. At an overridden gate the raw answer is immaterial, and at every other search gate the table supplies the recorded answer. Thus the transformation, target witness and decoding agree with a single run of the ordinary reduction. This proves correctness. All supplementary calls reduce to the target and Turing closure removes them. Applying the argument to each target gives the claim.
\end{proof}

\paragraph{End-of-Potential-Line.}
Use the layered version in~\cite[arXiv version, Definition 1 and Remark 1]{Further}, with one designated first-layer start and no allowed exits at the last layer. Layers and positions have binary indices. Each vertex proposes a position in the next layer and one in the previous layer, either of which can be absent. Discard out-of-range proposals and keep only reciprocal edges between consecutive layers. Add a new source one layer earlier pointing to the designated start. A solution is an endpoint of a nontrivial path other than the added source. A sink at the old start records a missing first edge. The cited formulation reports any other sink by its predecessor, including when the sink lies in the last layer. One edge lookup converts either representation to the other. Every other source of a nontrivial path is reported directly. This is the complete problem of~\cite[Theorem 1]{Further}. Keeping the full name of each vertex and ignoring the layer order gives the End-of-Line reduction, with missing pointers to self. Retaining the layer as the score and the successor as the next state gives the Sink-of-DAG reduction, since every real edge advances a layer. Thus a local search solution is a nontrivial move ending at a fixed point, so its destination is a sink. Give all unused names self-pointers. Both reductions are black-box, as required by Lemma~\ref{lem:lift}.

\subsection{A finite evaluation formulation}\label{sec:finite}

We include a continuous formulation so the role of the oracle is explicit even without a path representation. Use the maximum norm on the unit square. Take as input a positive rational tolerance \(\varepsilon\) and a rational Lipschitz bound \(L\) of at least one. Take the mesh \(h\) to be the largest reciprocal power of two at most both one and \(\varepsilon/(2(L+1)^2)\). The square grid of mesh \(h\) has polynomial-bit coordinates, since the number of halvings is bounded by a constant times the binary input length plus a constant.

Use Boolean circuits to evaluate a map \(g\) from grid points to rational points of the square and a potential \(p\) from rational points of the square to the unit interval. The domain of \(p\) comprises all rational points of the square fitting its input fields. Require by syntax that each field is wide enough for the grid coordinates and the entire corresponding output field of \(g\). This is a check on wire counts, independent of the values ever produced. Use canonical rationals, reducing fractions before lookup, and map malformed or out-of-range outputs to zero. For a grid point \(v\), the stopping test is
\begin{equation}\label{eq:clo}
                    p(g(v))\ge p(v)-\varepsilon ,
\end{equation}
which allows a decrease of at most the tolerance in this minimization problem. Return such a point or two inputs to either map whose output distance exceeds \(L\) times their input distance. The oracle gates act on bits.

\begin{proposition}\label{prop:finite}
This evaluation problem is CLS-complete and has both black-box reductions required in Lemma~\ref{lem:lift}.
\end{proposition}
\begin{proof}
For hardness use two-dimensional linear continuous local optimization~\cite[Definition 9, Theorem 6.4]{FGHS}. Appendix~\ref{app:fghs} justifies this step. Linear arithmetic circuits admit exact polynomial-time rational evaluation and a polynomial-bit Lipschitz bound in the maximum norm~\cite[Lemmas 3.3 and A.1]{FGHS}. Take a common bound of at least one for both circuits. Compute the grid precision first, then the output width for the map, then the input width for the potential and finally its output width for all such inputs. Unroll these evaluations into Boolean circuits. A bound violation is impossible, and a grid solution directly solves the original instance.

For local search, at a grid point \(v\) round the coordinates of \(g(v)\) to the nearest mesh multiples, breaking ties downward. Denote the resulting point by \(w\). Give \(v\) the integer score \(1+\lfloor 2(1-p(v))/\varepsilon\rfloor\). Move to \(w\) only if the score strictly increases, and otherwise stay. Add a score-zero start pointing to the origin. Unused names point to themselves. A Sink-of-DAG answer points to a fixed grid point \(v\). At this point
\[
                         p(w)>p(v)-\varepsilon/2 .
\]
Indeed, a decrease of at least half the tolerance would raise the floor by at least one and force a move. If~\eqref{eq:clo} fails, the potential difference between \(w\) and \(g(v)\) exceeds half the tolerance. These points witness a violation since rounding moves by at most \(h\) and \(Lh\le\varepsilon/2\) by the mesh choice and the fact that the square of \(L+1\) dominates \(L\).

For directed search, divide every grid square along its rising diagonal. For a grid vertex \(v\), choose as its color the least coordinate index \(i\) in \(\{1,2\}\) with positive \(v_i\) and \(g_i(v)\) at most \(v_i\), using color zero if no index qualifies. The left edge lacks color one and the bottom edge lacks color two, by the positivity test. The top and right edges lack zero since a coordinate equal to one qualifies. Consequently only the bottom boundary can have a side with colors zero and one.

Make one node per triangle and one per elementary bottom segment. Across an interior side colored zero and one, go from the triangle on the right to the one on the left when looking from zero to one. At a bottom side of those colors substitute the segment node for the missing triangle. Link consecutive bottom segments from left to right across a shared vertex of color zero. Feed the first segment from a new source. The bottom corners have colors zero and one, respectively. A segment receives from the left at a zero left endpoint and sends to the right at a zero right endpoint. Two zeros balance, two ones give isolation, and distinct colors give the complementary incidence through the triangle. A triangle using exactly zero and one has two such sides traversed in opposite color orders around its boundary, hence one incidence of each direction. A trichromatic triangle has one such side. All remaining triangles are isolated. Use name zero for the source and self-pointers for absent incidences and unused names. Thus every solution identifies a trichromatic triangle. Each neighbor needs only grid arithmetic and a constant number of evaluations.

At its color-zero vertex \(v\), the point \(g(v)\) dominates \(v\) coordinatewise, by the failed color tests on positive coordinates and the range restriction on zero coordinates. For each coordinate \(i\), let \(u\) be the vertex of color \(i\). Unless \(u,v\) witness a violation for \(g\),
\[
                    0\le g_i(v)-v_i\le (L+1)h .
\]
The lower bound is coordinatewise dominance. For the upper bound, the change in the map is at most \(Lh\), the color of \(u\) bounds \(g_i(u)\) by \(u_i\), and the coordinates of the two points differ by at most \(h\). Hence either \(v,g(v)\) witness a violation for \(p\) or \(v\) satisfies~\eqref{eq:clo}, since \(L(L+1)h\le\varepsilon\) by the chosen mesh. Both constructions and decoders use the supplied functions only through evaluations.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:main}]
Lemmas~\ref{lem:either} and~\ref{lem:lift} give the induction step for the stated complete problems, including Proposition~\ref{prop:finite}. Start with the ordinary complete problem, use the entire preceding problem as the oracle at each step, and include the first level by ignoring the gates. This gives all fixed levels and their union. Under the relaxed rule we again use the relaxed preceding relation at each step, since the same consistent transcript is acceptable. The finite evaluation statement concerns Boolean search gates with polynomial-length replies. It makes no assumption about exact real-valued search oracles.
\end{proof}

\section{The boundary for sink finding}\label{sec:sinks}

\subsection{One inner sink}

The uniqueness promise counts distinct solution names, disregarding unused padding. It applies to every inner instance that can be queried in any circuit evaluation with consistent valid earlier replies. This includes evaluations away from the path of the distinguished source. Use the fixed one-edge instance for a malformed input, with its unique sink decoding to the prescribed answer.

\begin{proposition}\label{prop:unique}
Under this promise, \(\SOL^{\SOL}\) reduces to \(\SOL\) by a uniform polynomial-time many-one reduction.
\end{proposition}
\begin{proof}
Use the history construction with inner trials from the matching of the queried instance itself. In each such matching there is one more unmatched positive copy than unmatched negative copies. A unique sink means exactly one unmatched positive copy, so every negative copy is matched. Induct on the number of completed queries. Initially the table is empty. If it contains only valid replies, the next fresh query is covered by the promise. Thus only a positive unmatched trial can supply a reply, and that reply is valid. A repeated query merely reads the table. Matched trials of either sign stop and are paired as before.

At a failed outer test starting on a negative copy, stop with no second incidence. At a failed outer test starting on a positive copy, complete the sink verifier as in Algorithm~\ref{alg:replay}. These are the only changes. The successful matches still obey Lemma~\ref{lem:reverse}. At either kind of terminal history every inner trial has positive sign, so the history has the sign of its outer copy. By Lemma~\ref{lem:edges} the negative terminals are sources, and every sink is a verified positive terminal. Asking for a sink in the constructed graph proves the result.
\end{proof}

\subsection{Two sinks hiding one value}\label{sec:blocks}

Fix an integer \(n\) of at least eight. Take \(n+1\) rows and \(n\) columns. For each row \(i\), one data cell gives a column \(X_i\). For each column \(j\) use a separate partial matching, called its block, on \(n+1\) left elements and \(n\) right elements. One cell per element gives its mate or, if unmatched, a flag and a label. Matched elements carry no label. All pointers are reciprocal. The following are promises on the data for the lower bound.
\begin{enumerate}
\item Each block has exactly two unmatched left elements and one unmatched right element.
\item Let \(\blank\) denote a special symbol distinct from every row. All three have the same label, which is a row or this symbol. A row label decodes to itself and \(\blank\) decodes to the first row.
\end{enumerate}
There is no promise relating different blocks or relating the labels to the \(X_i\). Let \(Y_j\) be the decoded label of block \(j\). The task is to exhibit a row \(i\) and an unmatched element of block \(X_i\) certifying
\begin{equation}\label{eq:hidden}
                            Y_{X_i}\ne i .
\end{equation}
This inequality is exactly the required failure of the proposed inverse. Such a row exists because the forward map has a larger domain than range.

\begin{lemma}\label{lem:realize}
The task reduces locally to \(\SOL^{\SOL}\) with a single inner gate in the predecessor circuit and no gate in the successor circuit. It also reduces locally to \(\SOL^{\EOL}\).
\end{lemma}
\begin{proof}
Index rows by the names starting at zero and columns by those starting at one. For the outer successor use \(X_i\). To compute the predecessor of column \(j\), ask for an unmatched left element in its block using the dummy pair construction of Section~\ref{sec:model}, then read and decode its label. Set the predecessor of zero to zero, and use self-pointers on extra names. If a gate is evaluated on an unused input, direct it to the first real block and ignore its answer. The input describes the block index, with the data accessible through the common oracle. It can be produced without querying the block.

Each inner Sink-of-Line instance has exactly two sinks. With End-of-Line gates a reverse failure may also be returned. Test the two directions by the local pointers and use a failing copy, giving priority to a forward failure. The common label makes every choice give the same predecessor. A forward outer failure cannot occur at a padding name. Its verification includes a query for the predecessor at the proposed column, so it supplies the required unmatched element. A constant number of data cells suffices to check the resulting certificate. The number of gates here counts the circuit description, even if the verifier evaluates that circuit more than once.
\end{proof}

\subsection{What an ordinary sink reduction would imply}\label{sec:count}

In the black-box model a probe reads one entire data cell. Computation between probes is free. A reduction may first probe the data to choose its target. It then specifies a finite target with one more left name than right name, a decision tree for each proposed forward and reverse pointer, and a decoder for every forward failure. We allow arbitrary target size. A forward pointer either names a right element or reports an immediate failure. This includes ordinary Sink-of-Line by treating a zero successor as an immediate failure at a nonzero name. Such a failure requires no reverse query. The cost includes preprocessing, one forward and the corresponding reverse evaluation, decoding, and checking the proposed answer. We sum the separate worst-case probe budgets for these operations. In particular the reverse budget is a maximum over all right names, so we may evaluate that map first. The answer check explicitly reads the proposed row and the claimed unmatched element in the indicated block.

A \emph{record} specifies values of distinct cells. Put \(D=\lfloor n/8\rfloor\), which fixes the maximum number of cells in the records we consider. For each record \(Q\) of size at most \(D\), let \(\mu(Q)\) denote its local mass. The empty record has mass one. All masses are nonnegative, and summing over the outcomes of any additional probe within the bound gives the previous mass. Inconsistent specifications have mass zero. We will require each positive record to extend to a promised input, and no positive record to contain the two observations certifying~\eqref{eq:hidden}.

\begin{lemma}[Counting]\label{lem:count}
The existence of such local probabilities precludes a deterministic reduction of cost at most \(D\) to ordinary Sink-of-Line.
\end{lemma}
\begin{proof}
Run preprocessing and fix a positive-mass leaf. Such a leaf exists by additivity. Use conditional masses obtained by adjoining that leaf's observations and dividing by its positive mass. Every deterministic decision tree within the remaining budget has total leaf mass one. For two queried functions the joint masses are independent of the order of evaluation. Indeed, for each pair of leaves the joint event is their union of assignments in either order. Incompatible leaves contribute zero.

Let \(U,V\) be the target left and right sets, and \(F,G\) its forward and reverse maps. For each \(u\) in \(U\) and \(v\) in \(V\), let \(p_{uv}\) be the conditional mass of a forward proposal from \(u\) to \(v\) confirmed by \(G\). A positive-mass forward failure could be continued through the decoder and the answer check to a positive leaf. On a promised completion the decoded answer must be correct, so this leaf would certify~\eqref{eq:hidden}, contrary to the hypothesis. For a fixed row, evaluate \(F\) first, then \(G\) at the proposed column. With failure of mass zero, the disjoint confirmed events have total mass one. For a fixed column, evaluate \(G\) first, then \(F\) at its proposed row. The confirmed events are again disjoint, now with total mass at most one. They have the same individual masses in either order by the joint-leaf argument above. It follows that
\[
                    |U|=\sum_{u\in U}\sum_{v\in V}p_{uv}\le |V| .
\]
The equality adds the unit row sums. The inequality sums the column bounds after exchanging the two finite sums. This contradicts the extra left name.
\end{proof}

Only short records need probabilities. A distribution on complete inputs avoiding all certified failures would contradict totality.

\subsection{A signed calculation on rows and columns}

Use a formal partial table assigning distinct columns to some rows and declaring some other columns empty. An assigned pair fixes both directions. For nonnegative integers \(z,k\), write \(\fall{z}{k}\) for the product of \(k\) consecutive decreasing integers starting at \(z\), using one for the empty product. For a table with \(m\) pairs and \(e\) empty columns, define its signed weight by
\begin{equation}\label{eq:omega}
                  \omega(m,e)=\frac{(-1)^e e!}{\fall{n}{m+e}} .
\end{equation}
This defines the weight of a \emph{specified} table, with a sign for each empty column. Only tables with at most \(D\) occupied or declared columns will be needed. Conflicting tables have weight zero.

When an unassigned row is queried, branch over all free columns. When a free column is queried, branch over all unassigned rows and one extra outcome declaring the column empty. Previously fixed entries have only their fixed outcome. For a table admitting another lookup,
\begin{align}
 (n-m-e)\omega(m+1,e)&=\omega(m,e),\label{eq:row}\\
 (n+1-m)\omega(m+1,e)+\omega(m,e+1)&=\omega(m,e).\label{eq:col}
\end{align}
The first equality cancels the new final denominator factor against the number of free columns. For the second, the empty outcome subtracts \(e+1\) times the weight of a new pair by~\eqref{eq:omega}. Subtracting \(e+1\) from the number \(n+1-m\) of unassigned rows leaves exactly the multiplier in~\eqref{eq:row}.

Thus lookups preserve total signed weight in any order. Each consistent final specification determines a unique branch in each order and receives its table weight. Row lookups alone give ordinary sampling without replacement.

\subsection{What a block reveals}

For \(s\) in \(\{1,2\}\), let \(D_s\) denote the uniform distribution on partial matchings in one block with \(s\) unmatched left elements and \(s-1\) unmatched right elements. Assign every unmatched element the same specified label. These laws are auxiliary. Only the short records of positive final mass must extend to the two-sink promise. For an owned column use \(D_1\) with its owner as label. For a formally empty column define the signed combination
\begin{equation}\label{eq:B}
                            Z=3D_1-2D_2 ,
\end{equation}
which assigns label \(\blank\) under both laws. The coefficients sum to one. Within the probe budget any nonzero weight revealing a blank is negative, as shown below.

Let \(R\) record at most \(D\) probes in one block. Let \(a,b\) count observed unmatched left and right elements, respectively, and \(c\) count distinct observed edges. Each pointer fixes its entire edge. Reject contradictory pointers, intersecting distinct edges and edges meeting a specified unmatched element. Ignoring labels, the probability is
\begin{equation}\label{eq:block}
 D_s(R)=
 \frac{\fall{s}{a}\fall{s-1}{b}\fall{n+1-s}{c}}
      {\fall{n+1}{a+c}\fall{n}{b+c}} .
\end{equation}
To see this, permute each side independently into slots and pair corresponding matched slots. The denominator counts placements of named elements. The first two numerator factors place unmatched elements and the third assigns distinct slots to edges. Incompatible labels give weight zero.

For a compatible record with at most one unmatched left and no unmatched right observed, ignoring labels gives
\[
                   \frac{D_2(R)}{D_1(R)}=2^a(1-c/n).
\]
Indeed the unmatched left factor doubles for one observation and is unchanged for none, and the ratio of the two edge factors telescopes to the fraction of unused slots among \(n\). The denominator is positive in this range since \(c\) is at most \(D\).

\begin{lemma}\label{lem:block}
On records of at most \(D\) probes, a nonzero contribution of \(Z\) with an observed unmatched element is negative. On compatible records showing only \(c\) edges, the ratio of \(Z\) to \(D_1\) is \(1+2c/n\).
\end{lemma}
\begin{proof}
If a right unmatched element or two left unmatched elements are observed, only the negative term in~\eqref{eq:B} can contribute. With one left unmatched element and no right one,
\[
                   Z(R)/D_1(R)=-1+4c/n\le -1/2 .
\]
The equality substitutes the ratio for one left observation into~\eqref{eq:B}, with blank labels understood. The inequality uses at most \(n/8\) observed edges. With no unmatched observation the same substitution uses the ratio \(1-c/n\), giving the asserted edge-only value.
\end{proof}

\subsection{Positivity after the signed calculation}

Given a record \(Q\), query the formal table on the rows whose \(X_i\) were read and the columns whose blocks were touched. Retain only branches agreeing with the row data. Multiply each final table weight by the product of the block weights of its observed records, using the law for its owner or for an empty column. The mass \(\mu(Q)\) is their sum. There is at most one table lookup per probe. The empty record has mass one by~\eqref{eq:omega}. Additivity follows by first refining to the same set of table lookups using~\eqref{eq:row} and~\eqref{eq:col}, then summing over the new cell. A row cell selects its prescribed table entry, while each block law is additive as a linear combination of genuine distributions.

\begin{lemma}\label{lem:positive}
All the resulting masses are nonnegative. Every positive record extends to data satisfying both promises, and none certifies a forward failure.
\end{lemma}
\begin{proof}
An unmatched cell reveals its label. An observed row forces its pair, a row label forces its column to be paired to that row, and a blank forces an empty column. Conflicts, zero weights in forced states and incompatible pointers all give zero mass. Discard these cases.

Let \(m,e\) count the forced pairs and empties. For each forced empty column the observed blank makes the block factor negative by Lemma~\ref{lem:block}. These \(e\) signs cancel the sign of~\eqref{eq:omega}. All forced owned blocks have positive factors.

Let \(J\) be the remaining touched columns and \(r\) their number. For each \(j\) in \(J\) let \(c_j\) count its observed edges. No unmatched element was observed there. Its weight when owned is positive and independent of the owner. Put \(\theta_j=2c_j/n\), the relative increment for an empty column from Lemma~\ref{lem:block}. We have
\[
                   m+e+r\le D,\qquad \sum_{j\in J}\theta_j\le 1/4 .
\]
The first bound charges each distinct forced entry or free touched column to a probe. The second charges each observed edge to at least one probe and uses the choice of \(D\).

Factor out the positive product consisting of the forced table weight, the forced block factors and the ordinary \(D_1\) factors for the free touched columns. For each free column \(j\), the remaining block factor is one plus \(\theta_j\) times the indicator that it is empty. Expand the product. For each subset \(K\) of \(J\), select the increment exactly on that subset. For such a subset write \(k\) for its size. Its coefficient multiplying the product of the \(\theta_j\) in \(K\) is
\begin{equation}\label{eq:relative}
 \frac{\omega(m,e+k)}{\omega(m,e)}
       =(-1)^k\frac{(e+1)\cdots(e+k)}{\fall{n-m-e}{k}} .
\end{equation}
The ratio results from specifying those \(k\) additional empty columns and summing out all other lookups by additivity. The equality cancels the common factorials and common denominator factors in~\eqref{eq:omega}. For the empty subset the numerator is an empty product, so the contribution is one.

For every nonempty subset the absolute coefficient is at most one. Each numerator factor is at most \(e+r\), hence at most \(D\), whereas every denominator factor is at least \(n-D+1\) by the first probe bound. For each positive \(k\) the sum of products over subsets of size \(k\) is at most the \(k\)-th power of the sum of the nonnegative increments, since expanding that power includes each subset product. Thus the total absolute contribution of nonempty subsets is at most
\[
                         \sum_{k=1}^{\infty}(1/4)^k=1/3 .
\]
The starting index excludes the constant term. The equality sums the geometric series with first term and ratio one quarter. The relative factor is therefore strictly positive, proving nonnegativity without any additive approximation to small masses.

For a positive record each observed block is consistent with a partial matching with at most two unmatched left and one unmatched right elements, carrying a common label. Reserve additional unseen elements until exactly those unmatched counts are reached. There are enough because each probe fixes at most one element on each side and only one eighth of the width can be probed. The remaining free sets have equal size and can be matched arbitrarily. Use the observed label throughout the block if present, and any label otherwise. Complete the unread row cells arbitrarily. These choices meet the two promises, which impose no global inverse condition.

Finally, once a row value and an unmatched element of its proposed block have both been read, the forced pair precludes a blank and forces the very same row label. A certificate of~\eqref{eq:hidden} therefore has zero mass.
\end{proof}

\begin{corollary}\label{cor:depth}
Even with the two promises, the sum of the probe budgets in Section~\ref{sec:count} must exceed \(\lfloor n/8\rfloor\) for a reduction to ordinary Sink-of-Line.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:positive} supplies the hypotheses of Lemma~\ref{lem:count}, which already allows the target to depend on the preprocessing leaf.
\end{proof}

\subsection{A common oracle}

\begin{proof}[Completion of Theorem~\ref{thm:negative}]
For each integer \(\ell\) of at least three written in unary, reserve a disjoint block of a Boolean oracle. Use a prefix of \(\ell\) ones followed by a zero. In the block for \(\ell\), take \(n=2^\ell\), which makes an address and a data cell encodable with a number of bits linear in \(\ell\). Encode each cell by its individual bits, using distinct tags for rows, columns, sides and bit positions. Only valid addresses of cell bits with this prefix belong to the block. All other addresses are exterior to it. Reading a bit can be simulated by one full cell probe. For each length the constructions in Lemma~\ref{lem:realize} give fixed nested circuits of size polynomial in \(\ell\) with access to the corresponding data. In particular the inner circuit description contains an index and oracle gates, so the matching itself is never written into the query.

Enumerate all pairs of deterministic polynomially clocked oracle machines for transformation and decoding, for each of the two nested problems. Normalize malformed outputs first. Substitute a fixed legal target and have the decoder ignore its solution and run the original decoder on the prescribed malformed-input answer. This preserves correctness with polynomial overhead.\par At a stage choose \(\ell\) so large that the new block has no previously fixed addresses. The clocks and the bound on the size of a produced circuit give a polynomial in \(\ell\) bounding preprocessing, two target evaluations, decoding, verification of the returned nested solution and checking the extracted row certificate. This includes all circuit evaluations and all reads of the common oracle in the verification. Increase \(\ell\) until this is at most \(\lfloor 2^\ell/8\rfloor\), possible by exponential growth. Fix all still unassigned bits outside the block up to the maximum address length of these computations. This is finite and can be done before seeing the new data.

If the normalized pair worked on all promised completions of this block, composing it with Lemma~\ref{lem:realize} would contradict Corollary~\ref{cor:depth}. Hence some promised completion has a target solution on which decoding fails. Fix the entire block accordingly. All bits needed to witness this failure are now fixed. Repeating and assigning the remaining bits arbitrarily gives one oracle defeating all proposed reductions for both problems. The block promises are required only on the hard instances used at the corresponding stages.

Thus the nested problem with End-of-Line gates is outside relativized PPADS. Use the same input encoding, malformed-input answer and padded reply width for End-of-Line and Sink-of-Line. Replace each End-of-Line gate by a Sink-of-Line gate on the same wires. Any consistent collection of sink replies is a consistent collection of endpoint replies, so it also verifies the original solution. This proves the second inclusion in the theorem. Omitting gates gives the first inclusion, now strict. Lemma~\ref{lem:realize} and Proposition~\ref{prop:unique} give the two assertions about the number of inner sinks.
\end{proof}

\section{Consequences and scope}

A reduction may use adaptive End-of-Line gates in both local directions without enlarging PPAD, provided it decodes every certified solution. The same principle holds for the stated CLS presentations. Fixed-depth collapse gives no uniform polynomial bound for variable depth and no bound on the path length from the source.

For PPADS, one gate in the predecessor circuit suffices for an oracle separation. Both sinks of each query give the same value, so uniqueness of the value cannot replace uniqueness of the sink in a black-box reduction. The unrelativized question remains open here.

\section*{AI Use Statement}
This work resulted from extensive interaction between the author and OpenAI Astra, with the author providing suggestions and critically checking Astra’s responses through iterative exchanges. OpenAI Astra was also used in writing and revising the manuscript through detailed prompts from the author, with Gemini Neon assisting in some parts. The author directed the process and evaluated the proposed ideas and arguments. Lean formalization files associated with the
main qualitative algorithmic statements and supporting results are available on GitHub https://github.com/hajiaghayi/PPADHierarchies.

\begingroup
\setlength{\parskip}{0pt}
\let\savedbib\thebibliography
\renewcommand{\thebibliography}[1]{\savedbib{#1}\setlength{\itemsep}{3pt}\setlength{\parsep}{0pt}}
\bibliographystyle{alpha}
\bibliography{Hierarchies}
\endgroup
\clearpage
\appendix
\section{The Lipschitz estimate in the reduction to linear CLS}\label{app:fghs}

Proposition~\ref{prop:finite} uses the hardness of two-dimensional linear continuous local optimization~\cite[Theorem 6.4]{FGHS}. Fearnley, Goldberg, Hollender and Savani (FGHS) prove this via gradient descent with finite differences. Near the boundary, a centered difference can sample the objective outside the unit square. In proving their Theorem~6.5, FGHS assert that a constant multiple of their Lipschitz bound suffices on the enlarged domain~\cite[Section 6.2, proof of Theorem 6.5]{FGHS}. We show where this estimate fails and why a larger bound of polynomial bit length suffices. The intersection theorem~\cite[Theorem 6.1]{FGHS} used in Section~\ref{sec:cls} is independent of this step.

\subsection{A cubic on the top edge}\label{app:cubic}

Let \(N\) be the side length of the integer grid in~\cite[Section 4]{FGHS}. Let \(f\) denote the objective on \([0,N]^2\), extended as in~\cite[Section 4.2]{FGHS} by evaluating the polynomial of the nearest unit cell. Each polynomial has degree at most three in each variable. Write \(D\) for the unit square and \(Q\) for \([-1,2]^2\). Use Euclidean norms unless stated otherwise. For a planar point \(z\), define the normalized objective \(\widehat{f}\) by
\[
  \widehat{f}(z)=N^{-1}f(Nz),\qquad
  \nabla\widehat{f}(z)=\nabla f(Nz).
\]
The first identity is the normalization of~\cite[Section 4.4]{FGHS}. In the second, the chain rule cancels the factor \(N^{-1}\). FGHS give the common Lipschitz bound \(2^{18}N^2\) for \(\widehat{f}\) and its gradient on \(D\).

The upper left cell \([0,1]\times[N-1,N]\) lies in a square of type E2~\cite[Section 4.1.3, Figure 11(b)]{FGHS}. At the left and right ends of its top edge the descent arrows point down and left, respectively. For real \(t\), let \(q(t)\) be the derivative of this cell polynomial in the second coordinate at \((t,N)\). It has degree at most three in \(t\), with data
\[
 q(0)=\tfrac12,\qquad q(1)=0,\qquad q'(0)=0,\qquad q'(1)=0 .
\]
The arrows encode the negative gradient with length one half. The downward arrow gives the positive vertical derivative, the leftward arrow gives zero, and both endpoint slopes of \(q\) are zero because the mixed derivatives vanish~\cite[Section 4.2, after (4)]{FGHS}. Hence
\[
 q(t)=\tfrac12(1-3t^2+2t^3).
\]
This polynomial satisfies all four conditions. Uniqueness follows since the difference of two such cubics would have double roots at both endpoints.

To the left of this edge on the same line, the upper left cell is uniquely nearest since it alone contains the closest point \((0,N)\). The extension therefore uses this polynomial all the way to \((-N,N)\). Let \(u\) and \(v\) denote \((-1,1)\) and \((0,1)\), respectively. These normalized points in \(Q\) are one unit apart, yet
\[
 \|\nabla\widehat{f}(u)-\nabla\widehat{f}(v)\|_2
 \ \ge\ |q(-N)-q(0)|=N^3+\tfrac32 N^2 .
\]
The norm dominates the absolute difference in the second coordinate. Substitution in the cubic gives the equality. The ratio of the required bound to \(2^{18}N^2\) is therefore at least \((N+3/2)/2^{18}\), unbounded as \(N\) grows. This disproves the estimate for the specified extension.

\subsection{A bound on the enlarged square}\label{app:bound}

\begin{lemma}\label{lem:extension}
Set \(B=2^{24}N^6\). This choice covers both derivative estimates below.
On \(Q\), the functions \(\widehat{f}\) and \(\nabla\widehat{f}\) are both \(B\)-Lipschitz.
\end{lemma}
\begin{proof}
For \(z\) in \(Q\), the coordinates of \(Nz\) lie in \([-N,2N]\). Subtracting the lower left corner of the selected cell, with coordinates in \([0,N-1]\), leaves local coordinates of magnitude at most \(2N\). Each of the sixteen coefficients has magnitude at most \(2^{10}N\) by~\cite[proof of Lemma 4.2]{FGHS}.

For indices \(i,j\) in \(\{1,2\}\), let \(\partial_i\) and \(\partial_{ij}\) denote coordinate derivatives. Within each piece,
\[
 \begin{aligned}
 |\partial_i\widehat{f}(z)| &\le 16\cdot 3\cdot 2^{10}N(2N)^5,\\
 |\partial_{ij}\widehat{f}(z)| &\le 16\cdot 9\cdot 2^{10}N^2(2N)^4 .
 \end{aligned}
\]
In the first line differentiation contributes a factor of at most three per term and leaves total degree at most five. In the second it contributes at most nine, leaves degree at most four and introduces one additional factor of \(N\) by the chain rule. The gradient norm is at most \(\sqrt{2}\) times the first bound. The Hessian operator norm is at most its Frobenius norm and hence at most twice the second bound. These norm bounds simplify to \(3\sqrt{2}\cdot 2^{19}N^6\) and \(9\cdot 2^{19}N^6\), respectively, both below \(B\).

On a shared edge the values and first derivatives agree by bicubic interpolation. Their traces are polynomials agreeing on an interval and hence on the whole line. This resolves ties between nearest cells even outside the grid. Split any segment in \(Q\) at the extended cell edges. Integrate the two derivative bounds on each piece, using either trace along a boundary. Values and gradients agree at the joins, and the lengths sum to the segment length.
\end{proof}

\subsection{The corrected reduction}\label{app:reduction}

Let \(\kappa\) be the positive Karush--Kuhn--Tucker (KKT) tolerance in the hard instances of~\cite[Theorem 4.1]{FGHS}. A point in \(D\) passes the KKT test if adding an outward normal to its gradient leaves a vector of norm at most \(\kappa\). Such normals are nonnegative combinations of active constraint normals, including the zero combination. Use \(B\) from Lemma~\ref{lem:extension} in the initial KKT instances. This only relaxes the Lipschitz and Taylor bounds, so the promises still hold and the KKT test is unchanged.

Let \(\Pi\) be Euclidean projection onto \(D\). Choose step size \(\eta\), descent tolerance \(\varepsilon\), spacing \(h\) and approximation error \(\delta\) by
\[
 \eta=\frac1B,\qquad \varepsilon=\frac{\kappa^2}{8B},\qquad
 h=\min\!\left\{1,\frac{\varepsilon}{8\eta B^2}\right\},\qquad
 \delta=\min\!\left\{\frac{\varepsilon}{4},\frac{Bh^2}{2}\right\}.
\]
The step size is the reciprocal Lipschitz bound and the tolerance converts step length to KKT error, as in~\cite[Proposition 5.4]{FGHS} with bound \(B\). The spacing keeps the samples in \(Q\) and limits the error in the update. The last choice controls both the value error and its amplification by division by \(h\).

\paragraph{Approximating the objective.}
The construction supplies \(N\), so \(B\) and all four parameters have polynomial bit length. Clip only the cell address, evaluating its polynomial at the original point. The circuits of~\cite[Lemma 4.2]{FGHS} still have polynomial size and only a constant number of products of two nonconstant inputs per path. Affine substitutions add none, preserving the hypothesis of~\cite[Section 3.1.3]{FGHS}. Apply~\cite[Theorem E.1]{FGHS} to \(z\mapsto\widehat{f}(3z-(1,1))\) on \(D\) with precision \(\delta\) and maximum-norm bound \(6B\). The affine map scales distances by three and Euclidean distance is at most twice the maximum-norm distance, ruling out a violation. Compose with the inverse affine map and let \(F\) denote the resulting linear arithmetic circuit. Constructed in polynomial time, \(F\) approximates \(\widehat{f}\) within \(\delta\) on \(Q\) and is defined on the whole plane. Linear circuits use rational constants, addition, subtraction, minimum, maximum and multiplication by constants.

\paragraph{Finite differences.}
For a scalar function \(H\) on \(Q\) and a point \(x\) in \(D\), define the vector \(d_h H(x)\) using the coordinate unit vectors \(e_i\) for \(i\) in \(\{1,2\}\) by
\[
 (d_h H(x))_i=\frac{H(x+h e_i)-H(x-h e_i)}{2h}.
\]
This is the centered difference of~\cite[Definition 10]{FGHS}. Replacing \(\widehat{f}\) by \(F\) costs at most \(\delta/h\) per coordinate because we divide two value errors by \(2h\).

For \(\widehat{f}\) the difference quotient averages its partial derivative along the sample segment. This average differs from the midpoint derivative by at most \(Bh/2\), since the mean distance to the midpoint is \(h/2\). Thus
\[
 \|d_h F(x)-\nabla\widehat{f}(x)\|_2
 \le \sqrt{2}\,(\delta/h+Bh/2)\le 2Bh .
\]
The first bound combines both coordinate errors. The second uses the cap \(Bh^2/2\) on \(\delta\) and rounds \(\sqrt{2}\) up to two.

Let \(g(x)\) be the approximate update and \(y\) the true update from \(x\), given by
\[
 g(x)=\Pi(x-\eta d_h F(x)),\qquad y=\Pi(x-\eta\nabla\widehat{f}(x)).
\]
Both definitions use the same step size and projection. If \(x\) solves the finite-difference instance with tolerance \(\varepsilon/4\), the decrease from \(F(x)\) to \(F(g(x))\) is at most \(\varepsilon/4\). Hence
\[
 \widehat{f}(x)-\widehat{f}(y)
 \le 2\delta+\varepsilon/4+2\eta B^2 h\le\varepsilon .
\]
The first bound includes two value errors, the stopping tolerance and the change in the update. Indeed, projection is nonexpansive, so the updates differ by at most \(2\eta Bh\) and \(\widehat{f}\) is \(B\)-Lipschitz. For the second bound the two errors together cost at most \(\varepsilon/2\) by the choice of \(\delta\), and the update costs at most \(\varepsilon/4\) by the choice of \(h\).

\paragraph{Decoding.}
We decode \(x\) to the true iterate \(y\). Write \(r\) for \(\|x-y\|_2\). The projection rule makes \(B(x-y)-\nabla\widehat{f}(x)\) an outward normal at \(y\). Its inner product with \(x-y\) is nonpositive, so the linear decrease \(\langle\nabla\widehat{f}(x),x-y\rangle\) is at least \(Br^2\). Consequently
\[
 \frac{B}{2}r^2\le \widehat{f}(x)-\widehat{f}(y)\le\varepsilon .
\]
The first inequality subtracts the Taylor error of at most \(Br^2/2\), obtained by integrating the Lipschitz gradient along the step. The second is the transfer above. Adding the outward normal to \(\nabla\widehat{f}(y)\) leaves a residual of norm at most \(2Br\) by the triangle inequality and the gradient bound. In particular,
\[
 2Br\le \sqrt{8B\varepsilon}=\kappa .
\]
The inequality follows from the step estimate and the equality from the choice of \(\varepsilon\) and positivity of \(\kappa\). Thus \(y\) passes the original KKT test. We compute it exactly from rational \(x\) in polynomial time~\cite[Lemma 3.3]{FGHS}.

\paragraph{Linear continuous local optimization.}
Let \(s\) count the gates of \(F\), and let \(C\) be the maximum of one and the ceilings of all absolute circuit constants. Set \(M=(2C)^s\). This bounds \(|F|\) on \(D\) by induction from unit input bounds, since each gate increases the running maximum by a factor of at most \(2C\). The integer \(M\) has polynomial bit length. Define potential \(p\) and tolerance \(\tau\) by
\[
 p(x)=\frac{F(x)+M}{2M},\qquad \tau=\frac{\varepsilon}{8M}.
\]
The shift and scale put \(p\) in the unit interval. The tolerance uses the same scale. Thus for every \(x\) in \(D\), multiplying the stopping test for \(p\) and \(g\) by \(2M\) recovers exactly the finite-difference test. The map \(g\) uses only linear circuit gates since division uses only constants and \(\Pi\) clips each coordinate. This proves the hardness assertions of~\cite[Theorems 6.5 and 6.4]{FGHS}.

For membership, the same conversion works for any linear objective circuit in any dimension, without an approximation hypothesis. Use two shifted copies per coordinate for the update and divide the input tolerance by \(2M\). Linear circuits admit polynomial-bit Lipschitz bounds~\cite[Lemma A.1]{FGHS}, so membership follows from~\cite[Proposition 5.6 and Theorem 6.1]{FGHS}.
\end{document}